\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=148mm,height=228mm,top=33mm,headheight=14pt,headsep=8mm,
            footskip=11mm,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs,microtype,tikz,fancyhdr}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Nonconvexity of the ground-state energy in electron number for nine fixed protons},
 pdfauthor={Gaozhe Jiang and Xingsi Liu},pdfsubject={Mathematical physics, Coulomb systems},
 pdfkeywords={electron number, molecular Hamiltonian, convexity, polarization}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Et}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\HH}{\mathcal H}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{https://doi.org/#1}}}
\newcommand{\email}{e0945601@u.nus.edu}
\newcommand{\liuemail}{e0134061@u.nus.edu}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Nonconvexity in electron number for nine fixed protons}{paper}
\begin{center}
{\LARGE\bfseries Nonconvexity of the ground-state energy\\[3pt]
 in electron number for nine fixed protons\par}
\vspace{10.92pt}
{\small\renewcommand{\arraystretch}{0.92}%
\begin{tabular}{@{}c@{}}
{\large Gaozhe Jiang}\\[4pt]
Institute of Operations Research\\
and Analytics\\
National University of Singapore, Singapore\\[2pt]
\textit{E-mail}\enspace\href{mailto:\email}{\texttt{\email}}
\end{tabular}\hfill
\begin{tabular}{@{}c@{}}
{\large Xingsi Liu}\\[4pt]
College of Design and Engineering\\
National University of Singapore\\
4 Engineering Drive 3, Singapore 117583\\[2pt]
\textit{E-mail}\enspace\href{mailto:\liuemail}{\texttt{\liuemail}}
\end{tabular}\par}
\end{center}

\begin{abstract}
We give a planar configuration of nine protons for which the ground-state
energy of the three-dimensional fermionic Coulomb Hamiltonian fails to be
convex in the electron number. For explicit rational positions dilated by
any factor \(L\ge100\), we prove that \(2E_3-E_2-E_4>1/(100L)\) in atomic
units. All three energies are isolated eigenvalues below their respective
ionization thresholds. The line through the two- and four-electron energies
lies strictly below the energy at every other integer, so the minimizing
electron number jumps from two to four as the chemical potential increases.
The proof reduces the leading interaction to the repulsion among protons
left unscreened by hydrogen atoms. A finite comparison of subsets gives
the sign, and localization with the hydrogen spectral gap gives the stated
threshold. For a fixed number of protons we also derive a polarization
expansion with a remainder of order \(\rho^{-6}\), uniform in the geometry
as the minimum separation \(\rho\) tends to infinity. By pairing protons
at just one of seven sites, we obtain a second violation, with eight
protons and four electrons, for all sufficiently large scales.
\end{abstract}
\noindent{\small\textbf{Keywords}\quad Coulomb Hamiltonian, electron number,
ionization energy, convexity, polarization\par}

\section{Introduction}\label{sec:intro}

Must each successive ionization of a molecule at fixed nuclear positions
require at least as much energy as the preceding one? For a fixed external potential, write
\(E_N\) for the ground-state energy with \(N\) electrons and
\(I_N=E_{N-1}-E_N\) for the ionization energy. The proposed ordering
\(I_N\ge I_{N+1}\) is precisely the discrete convexity inequality
\begin{equation}\label{eq:question}
             2E_N\le E_{N-1}+E_{N+1}.
\end{equation}
The question arises in density functional theory when one passes from
a fixed particle number to a prescribed mean particle number
\cite{pplb,lieb83}. At an integer mean, a violation of
\eqref{eq:question} makes a mixture of two different charge states
energetically preferable to that integer sector.

Di Marino, Lewin and Nenna \cite{dmln} disproved \eqref{eq:question}
for a Coulomb potential generated by six nuclei with small fractional
charges. They asked in their conclusion whether this could happen with
integer nuclear charges. Here every nucleus has charge one. The violation
occurs in a positive ion, with binding on both sides of the inequality.

\subsection{The Hamiltonian and the main result}
Let \(Y=(Y_1,\ldots,Y_M)\) be a configuration of distinct protons in \(\R^3\). In atomic
units the electronic Hamiltonian is
\begin{equation}\label{eq:ham}
 H_N(Y)=\sum_{\ell=1}^N\left(-\frac12\Delta_{x_\ell}
          -\sum_{i=1}^M\frac1{|x_\ell-Y_i|}\right)
          +\sum_{1\le\ell<m\le N}\frac1{|x_\ell-x_m|}.
\end{equation}
We take the usual form realization on
\(\HH_N=\bigwedge^N L^2(\R^3;\mathbb C^2)\), with the antisymmetric
\(H^1\) form domain. Put \(E_N(Y)=\inf\sigma(H_N(Y))\), \(E_0(Y)=0\),
and put
\begin{equation}\label{eq:defect}
 \Et_N(Y)=E_N(Y)+\sum_{i<j}\frac1{|Y_i-Y_j|},\quad
 \D_N(Y)=2E_N(Y)-E_{N-1}(Y)-E_{N+1}(Y).
\end{equation}
The nuclear repulsion cancels in \(\D_N=I_{N+1}-I_N\). Throughout a
comparison of electron numbers the positions \(Y\) are held fixed.

Consider the nine points \(R_i\) in the plane \(z=0\) given below. We index them in the
order \(A_-,A_+,B_-,B_+,C,D,P_-,P_+,Q\). All decimals are exact.
\begin{equation}\label{eq:geometry}
\begin{array}{lll}
 A_\pm=(\pm1,0), & B_\pm=(\pm2.3,0.6), & C=(0,0.8),\\
 D=(0,-1.4), & P_\pm=(\pm2.3,1.5), & Q=(0,-2.5).
\end{array}
\end{equation}

\begin{theorem}\label{thm:main}
Let \(Y=LR\) with \(R\) as in \eqref{eq:geometry}. For every real
\(L\ge100\),
\begin{equation}\label{eq:main}
                   \D_3(Y)>\frac1{100L}.
\end{equation}
More precisely, set \(\mu_*=(E_4-E_2)/2\) and
\(\ell(N)=E_2+(N-2)\mu_*\), with energies evaluated at \(Y\). Then
\begin{equation}\label{eq:global}
 E_N(Y)-\ell(N)>\frac1{200L}
 \qquad (N\in\N_0\setminus\{2,4\}).
\end{equation}
The energies \(E_2,E_3,E_4\) are isolated eigenvalues below the
essential spectrum.
\end{theorem}

At \(L=100\) the nuclear coordinates are integers in bohr. The estimate
below gives \(\D_3>1.0381\times10^{-4}\) hartree at this scale.
The binding assertion follows from the HVZ theorem and the
Zhislin--Sigalov binding theorem, since \(N\le M\) for the three
sectors in question (see \cite[Introduction]{al}). We prove
\eqref{eq:main} and \eqref{eq:global} in Section~\ref{sec:finite}.

\begin{cor}\label{cor:jump}
At chemical potential \(\mu_*\), exactly \(N=2,4\) minimize
\(E_N-\mu_*N\). For \(\mu\) sufficiently close to \(\mu_*\), the
unique minimizing number is two on the left and four on the right.
For each \(s\in[2,4]\) the minimum energy at mean electron number \(s\)
is \(\ell(s)\). The unique minimizing number distribution gives masses
\((4-s)/2\) and \((s-2)/2\) to two and four, respectively.
\end{cor}
\begin{proof}
Theorem~\ref{thm:main} gives the minimizers at \(\mu_*\). We have
\(\mu_*<0\) by binding. The proof of \eqref{eq:global} gives
\(L(E_N-\ell(N))\ge 0.55N-O(1)\) as \(N\to\infty\).
Hence only finitely many sectors can compete near \(\mu_*\). The two slopes there are \(-2\) and \(-4\).
For a probability law \(p_N\) of mean \(s\), summing
\(E_N\ge\ell(N)\) gives \(\sum_N p_NE_N\ge\ell(s)\), with equality
only for a law supported on \(\{2,4\}\). A mixture of ground states in these sectors attains
this value. Uniqueness concerns only the number distribution.
\end{proof}

\subsection{Mechanism and related work}
At large separation, \(N\le M\) electrons can form \(N\) hydrogen atoms.
At order \(L^{-1}\) these atoms are neutral. What remains is the repulsion
of the \(M-N\) bare protons. The decisive feature of \eqref{eq:geometry}
is that the best two sites for hydrogen atoms and the best four sites
are disjoint. No three-site choice screens enough of the nuclear
repulsion to match the average of these two arrangements.

The passage from a finite classical problem to a quantum violation
comes from \cite{dmln}. In that construction the small nuclear charges
allow the external potential to be adjusted, and the three-electron
sector is unbound. In our nine-site problem the geometry fixes all
one-body terms. The three outer protons \(P_-,P_+,Q\) in Fig.~\ref{fig:sets} change the
relative advantage of screening the six inner sites. This gives a
strict comparison using only inverse distances. Configuration changes
in connection with molecular candidates have also been discussed by
Mart\'{\i}nez Gonz\'alez and Ayers \cite{ayers}.

Paliwal~\cite{paliwal} proposes a ten-proton example with seventeen
electrons. Seven sites then carry hydride ions. Goel~\cite[Sec.~4.4]{goel}
observes that the same discrete comparison applies to seven vacant sites
with three electrons on the ten protons. Proposition~\ref{prop:reflection}
gives a common expansion on the two sides of neutrality. For the nine
points in \eqref{eq:geometry} it yields violations at both \(N=3\) and
\(N=15\) for large \(L\). The finite bound at \(N=3\) uses only the
one-electron hydrogen spectrum as atomic input.

Goel~\cite[Theorem~3]{goel} constructs ions with \(4q\) protons for
which a single jump skips asymptotically \(\sqrt{2q}\) consecutive
bound electron numbers as \(q\to\infty\). His explicit twelve-proton
example \cite[Theorem~4]{goel} and Theorem~\ref{thm:main} here both
give a jump from two to four electrons, with a bound three-electron
ground state. Section~\ref{sec:finite} compares the two estimates at
finite separation.

How few protons suffice for a positive-ion violation? Goel
\cite[Open Question~2]{goel} gives an upper bound of twelve from his
explicit example and points to ten via Paliwal's geometry. We obtain
nine with explicit integer coordinates and eight at sufficiently large
separation by pairing protons at just one site
(Section~\ref{sec:examples}). These are upper bounds. The minimum and
the coordinate growth needed for jumps of increasing width remain
undetermined by our results.

Section~\ref{sec:discrete} gives the finite comparison and
Section~\ref{sec:asymptotic} proves the large-distance result on both
sides of neutrality. Section~\ref{sec:finite} gives a separate proof
with explicit constants. In Section~\ref{sec:field} we keep the first
polarization correction uniformly over competing assignments of
electrons to nuclei. Related localization and spectral projection methods
occur in work on long-range interactions between neutral atoms
\cite{as,ana}. Here a charge interacting with a neutral atom gives a
term of order four in the inverse distance. Section~\ref{sec:pairs}
uses this term to prescribe local energies by changing only the proton
positions.

These results concern fixed nuclei. They do not address optimization of
the nuclear geometry, convexity for a single atom, or the classification
of external potentials for which \eqref{eq:question} holds
\cite[Open Problem 2]{lewin}.

\section{A discrete Coulomb problem}\label{sec:discrete}

For \(M\) distinct points \(R_i\) let \(V=\{1,\ldots,M\}\),
\(d_{ij}=|R_i-R_j|\), \(w_{ij}=d_{ij}^{-1}\), and \(p_i=\sum_{j\ne i}w_{ij}\).
For \(H\subset V\) define
\begin{equation}\label{eq:cost}
 C_R(H)=\sum_{\{i,j\}\subset H} w_{ij},\qquad
 C_k(R)=\min_{|H|=k} C_R(H),\qquad W=C_R(V).
\end{equation}
Every pair sum in the paper counts unordered pairs once, unless an
order is indicated. If \(S\) is the set of occupied sites, the total
weight of edges meeting \(S\) is
\begin{equation}\label{eq:coverage}
 G(S)=\sum_{i\in S}p_i-\sum_{\{i,j\}\subset S}w_{ij}
     =W-C_R(V\setminus S),\qquad G_n=\max_{|S|=n}G(S).
\end{equation}
In particular \(C_{M-n}(R)=W-G_n\).

\begin{lemma}\label{lem:arithmetic}
For the points \eqref{eq:geometry} the maximizers of \(G\) at sizes
two, three and four are precisely those in Table~\ref{tab:main}.
The number
\begin{equation}\label{eq:delta}
 \delta=G_2+G_4-2G_3=2C_6(R)-C_5(R)-C_7(R)
\end{equation}
satisfies \(0.0153934328<\delta<0.0153934411\).
Moreover,
\begin{equation}\label{eq:rows}
 0.9\le d_{ij}<5\ (i\ne j),\quad
 W<16.12,\quad \max_i p_i<4.02,\quad
 \max_i\sum_{j\ne i}w_{ij}^2<2.3.
\end{equation}
\end{lemma}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.79cm,y=.79cm,font=\footnotesize]
\foreach \a/\b/\c/\k in {-1/0/Am/1,1/0/Ap/2,-2.3/.6/Bm/3,2.3/.6/Bp/4,
  0/.8/C/5,0/-1.4/D/6,-2.3/1.5/Pm/7,2.3/1.5/Pp/8,0/-2.5/Q/9}{
  \coordinate (\c) at (\a,\b);
}
\foreach \offset/\n/\occupied in {0/2/{Am,Ap},6.1/3/{Am,Bp,D},12.2/4/{Bm,Bp,C,D}}{
 \begin{scope}[xshift=\offset*.79cm]
  \foreach \a/\b/\c in {-1/0/Am,1/0/Ap,-2.3/.6/Bm,2.3/.6/Bp,0/.8/C,
    0/-1.4/D,-2.3/1.5/Pm,2.3/1.5/Pp,0/-2.5/Q}{
   \coordinate (s\c) at (\a,\b);
   \draw[line width=.68pt,fill=white] (s\c) circle[radius=2.65pt];
  }
  \foreach \c in \occupied {\fill (s\c) circle[radius=2.85pt];}
  \node at (0,-3.17) {\small \(n=\n\)};
 \end{scope}
}
\foreach \c/\t in {Am/A_-,Ap/A_+,Bm/B_-,Bp/B_+,D/D,Q/Q}
 {\node[right=4.7pt,inner sep=1.1pt] at (\c) {\(\t\)};}
\foreach \c/\t in {Pm/P_-,Pp/P_+,C/C}
 {\node[above=4.8pt,inner sep=1pt] at (\c) {\(\t\)};}
\end{tikzpicture}
\caption{Maximizers of \(G\). Filled circles denote hydrogen atoms
and open circles denote bare protons at large separation.
Reflection gives the other maximizing triple.}
\label{fig:sets}
\end{figure}

\begin{table}[tb]
\centering\small
\caption{Integer comparison for \eqref{eq:geometry}. The last two
columns give the largest and second distinct values of \(A(S)\).
In the middle row the two signs are coupled.}\label{tab:main}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}crrlrr@{}}
\toprule
\(n\)&Sets&\(c_n\)&Maximizing sets&Largest&Next\\
\midrule
2&36&15&\(\{A_-,A_+\}\)&\(75\,194\,634\,466\)&\(72\,855\,891\,087\)\\
3&84&21&\(\{A_\pm,B_\mp,D\}\)&\(100\,836\,191\,243\)&\(100\,830\,743\,260\)\\
4&126&26&\(\{B_-,B_+,C,D\}\)&\(126\,631\,682\,390\)&\(124\,325\,566\,493\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Set \(K=10^{10}\) and \(b_{ij}=|10R_i-10R_j|^2\). The integers
\[
 a_{ij}=\left\lfloor\sqrt{\left\lfloor100K^2/b_{ij}\right\rfloor}
          \right\rfloor
 \quad\text{satisfy}\quad
 b_{ij}a_{ij}^2\le100K^2<b_{ij}(a_{ij}+1)^2 .
\]
Write \(A(S)\) for the sum of \(a_{ij}\) over the edges meeting \(S\).
To reproduce Table~\ref{tab:main}, start with
\(A(\varnothing)=0\). From a set of size less than four, append each
index \(i\) larger than every index already present, using
\[
 A(S\cup\{i\})=A(S)+\sum_{j\notin S\cup\{i\}}a_{ij}.
\]
This visits each subset once. At size \(n\) there are
\(c_n=36-\binom{9-n}{2}\) edges meeting the set, so
\(A(S)\le KG(S)<A(S)+c_n\) for \(n=2,3,4\). The separation of the
two columns exceeds \(c_n\), and the two best triples are reflections.
For the lower endpoint of \(K\delta\) we obtain
\[
 75\,194\,634\,466+126\,631\,682\,390
       -2(100\,836\,191\,243+21)=153\,934\,328 .
\]
The upper endpoint is larger by \(15+26+2\cdot21=83\).
Finally, \(81\le b_{ij}\le2197\) for distinct indices.
Summing \(a_{ij}+1\) over all edges and separately over each row
gives the bounds on \(W\) and \(p_i\) after division by \(K\).
The largest sum of \(100/b_{ij}\) in a row is less than \(2.267\).
Appendix~\ref{sec:hand} gives a shorter check of the sign by symmetry.
\end{proof}

\section{The leading interaction on either side of neutrality}
\label{sec:asymptotic}

Write \(e_j\) for the ground energy of \(j\) electrons at a single
proton, with \(e_0=0\) and \(e_1=-1/2\). Removing an electron from
a hydrogen atom costs \(\alpha_-=-e_1\), and adding one changes the
energy by \(\alpha_+=e_2-e_1\).

\begin{prop}\label{prop:reflection}
For fixed distinct \(R_1,\ldots,R_M\) and \(0\le k\le M\),
\begin{equation}\label{eq:reflection}
 \Et_{M\pm k}(LR)=M e_1+k\alpha_\pm+\frac{C_k(R)}L
                    +O_R(L^{-4/3})\qquad (L\to\infty).
\end{equation}
The minus sign requires only the one-electron atomic problem.
\end{prop}

Thus the same \(k\) sites are available for charges \(+1\) and \(-1\),
with the same leading repulsion. For \eqref{eq:geometry} and \(k=6\),
Lemma~\ref{lem:arithmetic} gives
\begin{equation}\label{eq:both}
 \D_3(LR)=\frac{\delta}{L}+O(L^{-4/3}),\qquad
 \D_{15}(LR)=\frac{\delta}{L}+O(L^{-4/3}).
\end{equation}
In particular there are two violations at the same geometry for all
sufficiently large \(L\). The explicit threshold \(L=100\) in
Theorem~\ref{thm:main} applies to \(N=3\) only.

\subsection{Localization}
We record the localization used throughout. Choose \(r>0\) so the balls
\(B(Y_i,2r)\) are disjoint with positive separation. Let \(\chi_i(x)\)
equal one for \(s=|x-Y_i|\le r\), equal
\(\cos(\pi(s-r)/(2r))\) for \(r<s<2r\), and vanish for \(s\ge2r\).
Set \(\chi_0=(1-\sum_i\chi_i^2)^{1/2}\), the exterior cutoff. Then
\begin{equation}\label{eq:ims}
 U(x)=\frac12\sum_{i=0}^M|\nabla\chi_i(x)|^2
   =\frac{\pi^2}{8r^2}\sum_{i=1}^M\one_{\{r<|x-Y_i|<2r\}}
    \quad\text{a.e.}
\end{equation}
For \(\lambda\in\{0,\ldots,M\}^N\) put
\(\Psi_\lambda=\prod_{\ell=1}^N\chi_{\lambda_\ell}(x_\ell)\Psi\).
Expanding the kinetic energy gives the IMS formula
\begin{equation}\label{eq:imsprod}
 \av{\Psi,H_N\Psi}
 =\sum_\lambda\left\langle\Psi_\lambda,
       \left(H_N-\sum_{\ell=1}^NU(x_\ell)\right)\Psi_\lambda
                                                    \right\rangle,
 \qquad \sum_\lambda\norm{\Psi_\lambda}^2=\norm\Psi^2 .
\end{equation}
Brackets denote quadratic forms when necessary. A localized vector
retains antisymmetry within each group of electrons with the same
label. We may discard symmetry between groups in a lower bound.
Conversely, products of internally antisymmetric states in disjoint
balls give fermionic trial states by antisymmetrization. Distinct
assignments of labels to particles have disjoint supports with positive
separation, hence their cross terms vanish in both the form and the
norm.

\begin{proof}[Proof of Proposition~\ref{prop:reflection}]
Take \(r=L^{2/3}\) for large \(L\). Let \(m_i\) count the electrons at
label \(i\), including \(m_0\) exterior electrons. Each exterior electron
costs at least \(-M/r\) before the localization error. Every interaction
between different inner groups can be replaced, on the localized
support, by its value for point charges at their centers, up to
\(O_R(r/L^2)\) in total. Indeed a displacement is at most \(4r\)
and the gradient of the kernel along it is \(O_R(L^{-2})\).
Including nuclear repulsion, the resulting interaction is
\begin{equation}\label{eq:point}
       \frac1L\sum_{i<j}\frac{(1-m_i)(1-m_j)}{d_{ij}} .
\end{equation}
Repulsions involving an exterior electron may be dropped.
The full localization error is \(O_R(r^{-2})\).

\smallskip\noindent
\emph{Fewer than or exactly \(M\) electrons.}
Put \(N=M-k\). Bound each inner electron below by \(e_1\) for its
one-center Hamiltonian. An exterior electron then loses
\(1/2-O_R(1/r)\) relative to \(N e_1\). If an inner label occurs twice,
a retained pair repulsion is at least \(1/(4r)\). Either penalty
dominates the \(O_R(1/L)\) interaction. In the remaining sectors there
are \(k\) empty sites and \eqref{eq:point} is exactly their Coulomb
cost divided by \(L\). This proves the lower bound. For the reverse
bound leave a minimizing set empty and put the cutoff hydrogen ground
state at each other site.

\smallskip\noindent
\emph{More than \(M\) electrons.}
The atomic facts needed here are
\[
       -1<e_2<e_1,\qquad e_j=e_2\quad(j\ge2).
\]
Hydrogen binds two electrons and cannot bind three or more
\cite{lieb84}. The energy equalities follow by HVZ and monotonicity
under addition of an electron at infinity. The strict lower bound on
\(e_2\) follows from positive repulsion in its bound state. Thus, for
each integer \(j\ge0\),
\[
       e_j\ge e_1+(j-1)\alpha_+,
       \qquad\text{with equality precisely for }j=1,2 .
\]
The electron group at site \(i\) has internal energy at least \(e_{m_i}\).
Summing for \(N=M+k\) gives at least \(Me_1+k\alpha_+-m_0\alpha_+\).
Since \(\alpha_+<0\), exterior electrons cost a positive amount for
large \(L\). Any inner occupation other than one or two also costs a
fixed positive amount. In the remaining sectors exactly \(k\) sites
are doubly occupied. Formula~\eqref{eq:point} gives the repulsion of
those \(k\) ions divided by \(L\). For an upper bound place hydride
ground states at a minimizing set and hydrogen ground states elsewhere.

For both trial functions, let \(\psi\) be a normalized atomic ground
state with \(j=1\) or \(2\) electrons and let \(\chi\) be the product of
its one-site cutoffs. The weak eigenvalue equation gives
\[
 \av{\chi\psi,(H_j(0)-e_j)\chi\psi}
       =\tfrac12\int |\nabla\chi|^2|\psi|^2=O(r^{-2}),
       \qquad \norm{\chi\psi}\longrightarrow1 .
\]
Here \(H_j(0)\) denotes the one-proton Hamiltonian at the origin,
and integration includes summation over spins. Normalize each factor
before antisymmetrizing. Since \(r^{-2}=r/L^2=L^{-4/3}\), both upper
bounds follow.
\end{proof}

\section{An explicit separation and a supporting line}\label{sec:finite}

In the twelve-proton example of Goel~\cite[Theorem~4 and Sec.~5]{goel},
let \(\Lambda\) denote the dilation of the six sites and \(p_i\) the
sum of their incident weights at site \(i\) before dilation. With nominal pair
length \(\Lambda/(10^6-3p_i/2)\), the partner attraction at the
proton center is \((-10^6+3p_i/2)/\Lambda\). Evaluating intersite
attractions at the pair centers adds \(-2p_i/\Lambda\), leaving
the site term \(-p_i/(2\Lambda)\) up to a common shift. The resulting
discrete problem maximizes the weight of a cut. Goel controls the errors
by localizing in balls of radius \(2\Lambda^{2/3}\) about the individual
protons and estimating Coulomb potentials pointwise.

The height above the chord at three electrons is
\(E_3-(E_2+E_4)/2=\D_3/2\). Goel proves that this height exceeds
\(0.016/\Lambda\) for \(\Lambda\ge10^{60}\), even if each proton is
displaced by up to one bohr. Theorem~\ref{thm:main} gives a height
above \(0.005/L\) for the fixed shape \eqref{eq:geometry} and
\(L\ge100\). To interpret the scales, the nominal pair lengths in
Goel's example exceed \(\Lambda/10^6\), while the shortest distance
in our example is \(0.9L\), or \(90\) bohr at \(L=100\).

Here the unpaired sites give the strict inequality directly through
\eqref{eq:delta}. To retain it at \(L=100\), we use spherical averaging
to cancel the mean Coulomb error in a product of hydrogen ground states.
The spectral gap then converts an \(O(L^{-2})\) residual in norm into
an \(O(L^{-4})\) energy error for distinct occupied centers
(Lemma~\ref{lem:distinct}).

Fix \(L\ge100\) and the geometry \eqref{eq:geometry}. We subtract the
hydrogen energies and reverse the sign,
\begin{equation}\label{eq:g}
       g_N=-L(E_N(LR)+N/2).
\end{equation}
We will compare \(g_N\) to \(G_n\) even when \(N\) exceeds the number
of nuclei. The following estimates make the dependence on the number
of electrons explicit.

\begin{prop}\label{prop:g}
Let \(\beta_j=2500\) for \(0\le j\le3\) and \(\beta_j=32000\) for
\(4\le j\le9\). Then
\begin{align}
 g_n&\ge G_n-\frac{2n}{L^3} &&(0\le n\le9),\label{eq:glo}\\
 g_N&\le\max_{0\le j\le\min(N,9)}
   \left\{G_j+2(N-j)+\frac{\beta_j}{L^3}\right\}
                                    &&(N\ge0).\label{eq:ghi}
\end{align}
\end{prop}

\subsection{Hydrogen orbitals and the variational bound}
Use \eqref{eq:ims} with \(r=L/10\). Its annuli are disjoint by
\eqref{eq:rows}, and \(U\le125/L^2\). The hydrogen Hamiltonian and its
normalized ground state are
\[
   h=-\tfrac12\Delta-|y|^{-1},\qquad
   \phi(y)=\pi^{-1/2}\ee^{-|y|}.
\]
On the spatial orthogonal complement of \(\phi\) the operator
\(h+1/2\) is at least \(3/8\), by the hydrogen spectrum. Its ground
state has tail
\begin{equation}\label{eq:tail}
 T(r)=\int_{|y|\ge r}\phi^2\dd y=(1+2r+2r^2)\ee^{-2r}
       \le\frac1{100L^2}\le10^{-6}.
\end{equation}
Indeed \(L^2T(L/10)\) decreases for \(L\ge100\), and at \(100\) the
first inequality follows from \(\ee>2.7\).

At each site of a maximizing \(n\)-set put the translated orbital
\(\phi\), multiplied by the corresponding \(\chi_i\) and normalized.
The excess of its atomic energy over \(-1/2\) is at most
\[
  \frac{125}{L^2}\frac{T(r)}{1-T(r)}<\frac2{L^4}
\]
by the cutoff identity in the preceding proof. The normalized densities
are radial with disjoint supports. Newton's theorem gives exactly
\(1/(Ld_{ij})\) for each intersite Coulomb integral, by two successive
spherical averages for an electron pair. There is no exchange integral
between disjoint orbitals. The electronic cross terms sum to
\(-G_n/L\), proving \eqref{eq:glo}.

\subsection{Electrons at distinct centers}
The key estimate retains the cancellation of the distant potentials
in the hydrogen ground state. A pointwise bound alone would be too
large at the stated separation.

\begin{lemma}\label{lem:distinct}
Fix a nonempty set \(S\) of \(j\) centers, and label one electron by
each \(i\in S\), with \(x_i=LR_i+y_i\) and \(|y_i|\le L/5\).
On states supported in this region, the electronic form, including
the subtraction of \(\sum_{i\in S}U(x_i)\), is bounded below by
\begin{equation}\label{eq:distinct}
                -\frac j2-\frac{G(S)}L-\frac{\beta_j}{L^4}.
\end{equation}
This bound holds without any symmetry assumption.
\end{lemma}

\begin{proof}
We work in one fixed spin component. Extend the potentials off the
localized region by putting \(z_i=y_i\one_{\{|y_i|\le L/5\}}\) and
\[
 f_{ij}(u)=\frac1{|L(R_i-R_j)+u|}-\frac1{Ld_{ij}} .
\]
Only multiplication operators are extended in this way. After removal
of \(-j/2-G(S)/L\), a lower bound for the form is \(A+B\), where
\begin{align}
 A&=\sum_{i\in S}(h_i+1/2),\qquad
 \Phi=\bigotimes_{i\in S}\phi(y_i),\nonumber\\
 V_1&=-\sum_{i\in S}\sum_{k\ne i}f_{ik}(z_i),\qquad
 V_2=\sum_{\substack{i<k\\i,k\in S}}f_{ik}(z_i-z_k),\label{eq:res}\\
 B&=V_1+V_2-\frac{125}{L^2}
                  \sum_{i\in S}\one_{\{|y_i|\ge r\}} .\nonumber
\end{align}
The sum over \(k\ne i\) in \(V_1\) runs over all nuclei. The product
ground state of \(A\) is \(\Phi\), and \(A\ge3/8\) on \(\Phi^\perp\).
Under \(|\Phi|^2\), both \(z_i\) and \(z_i-z_k\) have rotation-invariant
laws supported strictly inside the sphere of radius \(Ld_{ik}\).
Newton's theorem yields zero expectation for each \(f_{ik}\). Thus
\begin{equation}\label{eq:mean}
   0\ge\av{\Phi,B\Phi}=-125jT(r)/L^2\ge-1.25j/L^4 .
\end{equation}

For \(|u|<Ld_{ik}\) the reverse triangle inequality gives
\begin{equation}\label{eq:lip}
 |f_{ik}(u)|\le
 \frac{|u|}{L^2d_{ik}(d_{ik}-|u|/L)} .
\end{equation}
The coefficient of \(|u|/L^2\) is at most \(9w_{ik}^2/7\) for
one displacement and \(9w_{ik}^2/5\) for a difference of two.
The latter coefficient is also at most \(20/9\). Using
\(|z_i-z_k|\le |z_i|+|z_k|\) and summing rows in \eqref{eq:rows} gives
\[
 L^2|V_1+V_2|\le (9/7+9/5)\,2.3\sum_{i\in S}|z_i|
                       \le7.1\sum_{i\in S}|z_i| .
\]
In particular \(\norm B_\infty\le1.42j/L+125j/L^2\). It follows that
\begin{equation}\label{eq:gap}
 3/8-\norm B_\infty>\gamma_j,\qquad
 \gamma_j=\begin{cases}0.28&j\le3,\\0.13&4\le j\le9.\end{cases}
\end{equation}

We next estimate \(B\) on \(\Phi\). The summands of \(V_1\) grouped
by \(i\) are independent and centered. Each group is bounded by
\(3|z_i|/L^2\), since \(2.3\cdot9/7<3\).
We have \(\mathbb E|z_i|^2\le3\) and
\(\mathbb E|z_i-z_k|^2\le6\) under the product law. Using orthogonality
for \(V_1\) and the triangle inequality for \(V_2\), we obtain
\begin{align}
 L^2\norm{B\Phi}
 &\le 3\sqrt{3j}
   +\sqrt6\min\left\{\frac{20}9\binom j2,\,
                         \frac95\,\frac{2.3j}2\right\}
   +125j\sqrt{T(r)}\nonumber\\
 &< b_j,\qquad
 b_j=\begin{cases}26&j\le3,\\63&4\le j\le9.\end{cases}
 \label{eq:resnorm}
\end{align}
For the second alternative in the minimum each unordered pair uses
half of the two corresponding row contributions.

Finally write \(u=a\Phi+v\) with \(v\perp\Phi\). By
\eqref{eq:mean}--\eqref{eq:resnorm},
\begin{align*}
 \av{u,(A+B)u}
 &\ge -\frac{1.25j}{L^4}|a|^2
       -\frac{2b_j}{L^2}|a|\norm v+\gamma_j\norm v^2\\
 &\ge -\frac{1.25j+b_j^2/\gamma_j}{L^4}|a|^2
 \ge -\frac{\beta_j}{L^4}\norm u^2 .
\end{align*}
Summing over spin components proves \eqref{eq:distinct}.
\end{proof}

\subsection{All remaining sectors}
\begin{proof}[Proof of \eqref{eq:ghi}]
In a term of \eqref{eq:imsprod} choose one electron at each occupied
inner label. Let \(S\) be these labels and \(j=|S|\). Apply
Lemma~\ref{lem:distinct} to the chosen electrons with their mutual
repulsions. For \(j=0\) the corresponding form is zero.

For every additional electron at an inner label \(i\), retain only
its repulsion from the chosen electron there. This costs at least
\(5/(2L)\), because the diameter of the localization ball is \(2L/5\).
The one-electron case of Lemma~\ref{lem:distinct} bounds the resulting
contribution from below by
\[
  -\frac12-\frac{p_i}L-\frac{2500}{L^4}+\frac5{2L}
                  \ge-\frac12-\frac2L .
\]
No pair has been used twice. For an exterior electron the nearest
nucleus is at least \(L/10\) away and all others are at least
\(0.45L\) away. Its energy, with the localization subtraction, is
at least \(-30/L-125/L^2>-1/2\). Dropping all remaining repulsions
gives a lower bound. Each of these form estimates applies with the
other variables fixed and then integrated, so correlations among the
groups are unrestricted. Summing the sectors proves \eqref{eq:ghi}.
\end{proof}

\subsection{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(n=2,3,4\), Table~\ref{tab:main} and \(G_1<4.02\) show that
the maximum in \eqref{eq:ghi} occurs at \(j=n\). Combining the upper
estimate for \(g_3\) with the two lower estimates for \(g_2,g_4\) gives
\begin{equation}\label{eq:threshold}
 L\D_3=g_2+g_4-2g_3\ge\delta-\frac{5012}{L^3}
       >0.0103814328 .
\end{equation}
This proves \eqref{eq:main} and also \eqref{eq:global} at \(N=3\).

To compare with every other sector, set
\[
 \sigma=-L(\mu_*+1/2)=\frac{g_4-g_2}2,\qquad
 \tau=g_2-2\sigma=g_4-4\sigma .
\]
The same table and Proposition~\ref{prop:g} give
\(2.55<\sigma<2.60\) and \(\tau>2.30\). In particular
\begin{equation}\label{eq:line}
 L(E_N-\ell(N))=\tau-(g_N-\sigma N).
\end{equation}
By \eqref{eq:ghi}, \(g_N-\sigma N\) is at most the maximum over
\(0\le j\le\min(N,9)\) of
\begin{equation}\label{eq:all}
        G_j-2.55j-0.55(N-j)+0.032 .
\end{equation}
For \(j=0,1\) or \(5\le j\le9\), one has \(G_j-2.55j<2.20\).
For \(j\ge5\) this follows from
\(G_j\le16.12-\binom{9-j}{2}/5\), using \eqref{eq:rows}.
For \(2\le j\le4\) the table gives \(G_j-2.55j<2.47\). If
\(N\notin\{2,3,4\}\), this latter case requires \(N-j\ge1\).
Thus \eqref{eq:all} is less than \(2.232\) in all cases under
consideration. The right side of \eqref{eq:line} exceeds \(0.068\)
and grows at least as \(0.55N-O(1)\). This proves
\eqref{eq:global} and the growth estimate used in Corollary~\ref{cor:jump}.
\end{proof}

\begin{remark}\label{rem:hf}
The three-point estimate \eqref{eq:threshold} holds also for the
infima restricted to fully aligned spins or to single Slater
determinants. The lower bound on \(E_3\) was proved without symmetry
restrictions, and both upper bounds on \(E_2,E_4\) use determinants
that may be given a common spin.
\end{remark}

\section{A uniform polarization expansion}\label{sec:field}

We next allow the distances between nuclei to grow at different rates.
The motion of a hydrogen electron in the field of the bare protons
contributes at second order in that field. This correction is useful
when two length scales are present.

For \(Y=(Y_i)_{i=1}^M\) put \(\rho=\min_{i\ne j}|Y_i-Y_j|\), and
use \(C_Y\) as in \eqref{eq:cost}. Given a set \(H\) of bare protons,
let
\begin{equation}\label{eq:field}
 F_i(H)=\sum_{h\in H}\frac{Y_h-Y_i}{|Y_h-Y_i|^3},
                   \qquad i\notin H .
\end{equation}
This is the force on an electron at \(Y_i\) from the protons in \(H\).

\begin{theorem}\label{thm:polar}
Fix \(M\ge2\). As \(\rho\to\infty\), uniformly over all geometries
and all \(0\le n\le M\),
\begin{equation}\label{eq:polar}
 \Et_n(Y)=-\frac n2+
 \min_{|H|=M-n}\left\{ C_Y(H)-\frac94
                     \sum_{i\notin H}|F_i(H)|^2 \right\}
                     +O_M(\rho^{-6}).
\end{equation}
\end{theorem}

The minimum in \eqref{eq:polar} is taken after including the response
of each occupied site to the total force. In particular no positive
gap between the best and second best sets \(H\) is assumed. The
remainder allows interactions of order \(\rho^{-6}\) between two
neutral atoms.

\begin{proof}
The case \(n=0\) is exact. For \(n\ge1\) we use
\eqref{eq:ims}--\eqref{eq:imsprod} with \(r=c\rho\) and
\(c=1/(100M^2)\).

\smallskip\noindent
\emph{Reduction to distinct labels.}
An exterior electron loses at least \(1/2-O_M(\rho^{-1})\) relative
to the hydrogen energy, while all attractions of inner electrons to
other nuclei are \(O_M(\rho^{-1})\) in total. Without an exterior
electron a repeated label gives a repulsion of at least \(1/(4c\rho)\).
The off-center attractions then have magnitude at most
\(M^2/((1-2c)\rho)\). Since
\[
 (4c)^{-1}-M^2/(1-2c)>\binom{M}{2},
\]
these sectors, even with the localization loss \(O_M(\rho^{-2})\),
lie above \(-n/2+\binom M2/\rho\) for large \(\rho\). This suffices
for the lower bound in \eqref{eq:polar}.

\smallskip\noindent
\emph{The interaction on a fixed sector.}
Let \(H\) be the unoccupied sites, \(S=V\setminus H\) and
\(o_i=\one_{\{i\in S\}}\). Label the electrons by \(i\in S\) with
\(x_i=Y_i+y_i\). Set \(z_i=y_i\one_{\{|y_i|\le2r\}}\) on \(S\)
and \(z_i=0\) on \(H\). For each \(i<j\) put \(D=Y_i-Y_j\) and
\(f_D(u)=|D+u|^{-1}-|D|^{-1}\).
After subtraction of \(C_Y(H)\) from the intersite terms, including
nuclear repulsion, their sum on the localized support is
\begin{equation}\label{eq:residual}
 V_{\rm int}=\sum_{i<j}
 \big\{-o_i f_D(z_i)-o_j f_D(-z_j)+o_io_j f_D(z_i-z_j)\big\}.
\end{equation}
Use this extension everywhere. As in Lemma~\ref{lem:distinct} let
\(A=\sum_{i\in S}(h_i+1/2)\) and \(\Phi=\bigotimes_{i\in S}\phi(y_i)\).
Newton's theorem and \eqref{eq:lip} in the new coordinates give
\begin{equation}\label{eq:Wcontrol}
 \av{\Phi,V_{\rm int}\Phi}=0,\qquad
 |V_{\rm int}|\le C_M\rho^{-2}\sum_{i\in S}|z_i|
                    \le C'_M\rho^{-1}.
\end{equation}
Constants in the remainder of the proof depend only on \(M\).

\smallskip\noindent
\emph{Expansion on the ground vector.}
For \(|u|\le4r\),
\[
 f_D(u)=-\frac{D\cdot u}{|D|^3}
      +\frac{3(D\cdot u)^2-|D|^2|u|^2}{2|D|^5}
      +O(|u|^3|D|^{-4}).
\]
The linear terms for two occupied centers cancel in
\eqref{eq:residual}. All moments of \(|\Phi|^2\) are finite, and
replacing the \(z_i\) by \(y_i\) in the two Taylor polynomials on
\(\Phi\) costs exponentially little in norm. We obtain
\begin{equation}\label{eq:bc}
 V_{\rm int}\Phi=b+d+O_{L^2}(\rho^{-4}),\qquad
 b=-\sum_{i\in S}(F_i(H)\cdot y_i)\Phi .
\end{equation}
Here \(b\) is odd under simultaneous inversion of all \(y_i\) and
\(\norm b=O(\rho^{-2})\). The quadratic term \(d\) is even and
\(\norm d=O(\rho^{-3})\). These are estimates on a vector in \(L^2\).
The Taylor polynomials need no global operator bound.

Let \(P=|\Phi\rangle\langle\Phi|\), \(Q_0=1-P\), and
\(\eta=(A|_{\Phi^\perp})^{-1}b\). The explicit hydrogen response is
\begin{equation}\label{eq:eta}
 \eta=-\sum_{i\in S}(F_i(H)\cdot y_i)(1+|y_i|/2)\Phi .
\end{equation}
Indeed, conjugation of \(h+1/2\) by \(\phi\) gives the differential
expression \(-\Delta/2+(y/|y|)\cdot\nabla\). Applied to
\((a\cdot y)(1+|y|/2)\) this gives \(a\cdot y\), also weakly at the
origin. The vector in \eqref{eq:eta} belongs to the operator domain
and is odd. Mixed terms vanish by spherical symmetry. Writing
\(s=|y|\) in the one-electron law \(\phi^2\dd y\), we have
\(\mathbb E s^m=(m+2)!/2^{m+1}\). Hence
\begin{equation}\label{eq:alpha}
 \av{b,\eta}=\frac{\mathbb E(s^2+s^3/2)}3
                \sum_{i\in S}|F_i(H)|^2
              =\frac94\sum_{i\in S}|F_i(H)|^2 .
\end{equation}

\smallskip\noindent
\emph{Control of the remainder.}
To account for localization set
\[
 U_*=\frac{\pi^2}{8r^2}\sum_{i\in S}\one_{\{|y_i|\ge r\}},\quad
 B=V_{\rm int}-U_*,\quad q=Q_0B\Phi,\quad
 T=Q_0(A+B)Q_0\big|_{\Phi^\perp}.
\]
On the localized region \(U_*\) majorizes the IMS subtraction.
Both \(\norm{U_*\Phi}\) and \(\norm{U_*\eta}\) are exponentially
small. Equation~\eqref{eq:Wcontrol} gives \(T\ge3/8-O(\rho^{-1})\).
Its first pointwise bound, together with \eqref{eq:eta}, also gives
the stronger estimate on the response vector
\[
        \norm{B\eta}=O(\rho^{-4}),\qquad \norm\eta=O(\rho^{-2}).
\]
Consequently \(\norm{q-T\eta}=O(\rho^{-3})\) by \eqref{eq:bc}
and \(A\eta=b\). Using the bounded inverse on the complement, we find
\begin{align}
 \av{q,T^{-1}q}
 &=2\operatorname{Re}\av{q,\eta}-\av{\eta,T\eta}
       +\av{q-T\eta,T^{-1}(q-T\eta)}\nonumber\\
 &=\av{b,\eta}+O(\rho^{-6}). \label{eq:inverse}
\end{align}
Indeed \(\av{d,\eta}=0\) by parity, so the first inner product
differs from \(\av{b,\eta}\) by \(O(\rho^{-6})\). The contribution
of \(B\) to the second is of the same order. This cancellation
removes the possible term of order \(\rho^{-5}\).

For \(u=a\Phi+v\), \(v\perp\Phi\), completion of the square gives
\[
 \av{u,(A+B)u}
 \ge |a|^2\big(\av{\Phi,B\Phi}-\av{q,T^{-1}q}\big)
 \ge \big(-\av{b,\eta}-C_M\rho^{-6}\big)\norm u^2 .
\]
Here \(\av{\Phi,B\Phi}\) is nonpositive and exponentially small.
The bound holds for each spin component. Equations
\eqref{eq:imsprod}, \eqref{eq:alpha} and \eqref{eq:inverse} give the
desired lower bound after taking the minimum over \(H\).

\smallskip\noindent
\emph{Matching trial state.}
Take \(u=\Phi-\eta\) for a minimizing \(H\). Its squared norm is
\(1+O(\rho^{-4})\). By the same parity cancellation and
\eqref{eq:Wcontrol}--\eqref{eq:eta},
\[
 \av{u,(A+V_{\rm int})u}
 =\av{b,\eta}-2\operatorname{Re}\av{\eta,V_{\rm int}\Phi}
       +\av{\eta,V_{\rm int}\eta}
 =-\av{b,\eta}+O(\rho^{-6}).
\]
Normalization changes this expectation by \(O(\rho^{-8})\).
Cutting off each coordinate by its \(\chi_i\) has exponentially small
\(H^1\) error by \eqref{eq:eta}. The form error is exponentially small
as well by Hardy's inequality and boundedness of \(V_{\rm int}\).
On this support the extended interaction is the physical one. Give the
electrons a common spin and antisymmetrize. The quotient is unchanged
because the permutation images have separated supports. This proves
\eqref{eq:polar}.
\end{proof}

\section{Prescribing local energies with pairs of protons}\label{sec:pairs}

For distinct sites \(R_1,\ldots,R_m\) and \(v_i\le0\), consider the
finite problem
\begin{equation}\label{eq:fv}
 f_v(k)=\min_{\substack{J\subset\{1,\ldots,m\}\\ |J|=k}}
       \left\{\sum_{i\in J}v_i+C_R(J)\right\}.
\end{equation}
A common shift of the \(v_i\) adds an affine function of \(k\) and
preserves every second difference. Thus the sign restriction on the
\(v_i\) is immaterial for the convexity question.

\begin{cor}\label{cor:realize}
Let \(m\ge2\) and fix a unit vector \(e\). At site \(i\) place one
proton at \(t^4R_i\) when \(v_i=0\). When \(v_i<0\), place a pair at
\begin{equation}\label{eq:dimer}
       t^4R_i\pm\tfrac12 a_i t\,e,\qquad
            a_i=\left(\frac9{-4v_i}\right)^{1/4}.
\end{equation}
For this single configuration \(Y(t)\) of \(M=m+\#\{i:v_i<0\}\)
protons, simultaneously for \(0\le k\le m\),
\begin{equation}\label{eq:realized}
 \Et_{M-k}(Y(t))=-\frac{M-k}2+t^{-4}f_v(k)+O_{R,v}(t^{-6})
                    \qquad (t\to\infty).
\end{equation}
\end{cor}

\begin{proof}
The minimum separation is bounded below by a positive multiple of \(t\).
Call an unoccupied proton a vacancy. For \(k\le m\) one can put the
vacancies at distinct sites at a cost of order \(t^{-4}\) or less.
Two vacancies in one pair cost at least \(1/(a_i t)\), while the
entire polarization correction is \(O(t^{-4})\). Hence they cannot
occur in a minimizing set of \eqref{eq:polar} for large \(t\).

Between vacancies at different sites the inverse distance is
\(t^{-4}|R_i-R_j|^{-1}+O(t^{-7})\). At the occupied proton of a pair
with one vacancy, the force due to its partner has magnitude
\(a_i^{-2}t^{-2}\). All other vacant sites contribute \(O(t^{-8})\)
to the force. The polarization energy there is therefore
\[
       -\tfrac94 a_i^{-4}t^{-4}+O(t^{-10})
                    =v_it^{-4}+O(t^{-10}).
\]
At every other occupied proton the correction is \(O(t^{-16})\).
Theorem~\ref{thm:polar} now gives \eqref{eq:realized}.
\end{proof}

\subsection{Two realizations of the same discrete energy}
Goel~\cite[Proposition~4.1]{goel} assigns a price \(P_i\) to each of
\(m\) sites. With \(P_*=\min_iP_i\) and \(v_i=P_*-P_i\), his objective
and \eqref{eq:fv} satisfy
\[
 U_P(J)=C_R(J)-\sum_{i\in J}P_i,\qquad
 f_v(k)=\min_{|J|=k}U_P(J)+kP_* .
\]
The affine term cancels in every second difference.

\smallskip\noindent
\emph{Occupied sites.}
Goel puts two protons at \(\Lambda R_i\pm s_i e/2\) at every site,
where \(s_i=\Lambda^{4/5}+d_i\Lambda^{3/5}\) and
\(d_i=2p_i-P_i\), with \(p_i=\sum_{j\ne i}w_{ij}\). Denote this
configuration by \(Y^{\rm G}(\Lambda)\). These pair lengths differ
from those in his explicit twelve-proton example.

For fixed sites and prices, we can recover the expansion in
\cite[Eq.~(19)]{goel} from Theorem~\ref{thm:polar}. The minimum
separation satisfies \(\rho\sim\Lambda^{4/5}\), so the remainder
in \eqref{eq:polar} is \(O(\Lambda^{-24/5})\).
Subtract the nuclear repulsion from
\eqref{eq:polar}. In its discrete minimum, an empty pair contributes
zero to the intrapair energy. A pair with one or two occupied protons
contributes
\[
 -s_i^{-1}=-\Lambda^{-4/5}+d_i/\Lambda+O(\Lambda^{-6/5}).
\]
Intersite terms are \(O(\Lambda^{-1})\) in total and the
polarization term is \(O(\Lambda^{-16/5})\). For \(k\le m\), moving
an electron from a doubly occupied pair to an empty one therefore
lowers the discrete energy by \(\Lambda^{-4/5}+O(\Lambda^{-1})\).
Thus the minimum uses \(k\) distinct pairs for large \(\Lambda\).
Replacing an intersite inverse distance by \(w_{ij}/\Lambda\) costs
\(O(\Lambda^{-6/5})\), since the displacements are \(O(\Lambda^{4/5})\).
For the set \(J\) of occupied pairs, this gives a remote attraction
\(-2p_i/\Lambda\) per \(i\in J\) and mutual repulsion
\(C_R(J)/\Lambda\) to this accuracy. Hence
\[
 E_k(Y^{\rm G}(\Lambda))=
 -k(1/2+\Lambda^{-4/5})+\Lambda^{-1}\min_{|J|=k}U_P(J)
 +O_{R,P}(\Lambda^{-6/5}).
\]
Goel obtains a remainder \(O(\Lambda^{-16/15})\) by localization
at radius \(2\Lambda^{8/15}\) and separately controls all \(k>m\)
for chemical potentials within \(O(\Lambda^{-1})\) of
\(-1/2-\Lambda^{-4/5}\) \cite[Proposition~4.1]{goel}. Our estimate
above is for fixed \(m\) and \(k\le m\) only.

\par\medskip\noindent
\emph{Vacant sites.}
In Corollary~\ref{cor:realize}, \(J\) indexes vacancies at sites
separated on the scale \(t^4\). A vacancy in a pair polarizes the
hydrogen atom at distance \(a_it\), giving the local energy
\(-9/(4a_i^4t^4)\).
Sites with \(P_i=P_*\) need only one proton each. Thus
\(M=m+\#\{i:P_i>P_*\}\) protons suffice. For \(1\le k<m\), the
preceding expansion and \eqref{eq:realized} give
\[
 \lim_{\Lambda\to\infty}\Lambda\D_k(Y^{\rm G}(\Lambda))
 =2f_v(k)-f_v(k-1)-f_v(k+1)
 =\lim_{t\to\infty}t^4\D_{M-k}(Y(t)).
\]
The reversal of the two neighboring sectors leaves the limiting defect unchanged.

\subsection{Examples}\label{sec:examples}
Write \(\delta_v(k)=2f_v(k)-f_v(k-1)-f_v(k+1)\). By
Corollary~\ref{cor:realize}, \(\delta_v(k)>0\) implies a violation at
\(N=M-k\) for all sufficiently large \(t\). In each example the nuclei
stay fixed across the three electron numbers.

\smallskip\noindent
\emph{One pair, \(M=8\) and \(N=4\).}
Take seven sites, starting with \((-1,0,0),(1,0,0)\), followed by
\[
 \left(-\tfrac9{10},\tfrac{11}{10}\cos(2\pi j/3),
                    \tfrac{11}{10}\sin(2\pi j/3)\right)
                    \qquad(j=0,1,2),
\]
and ending with \((2.8,0,0),(4.2,0,0)\). Set \(v_1=-0.4\)
and \(v_i=0\) for \(i\ge2\). Equivalently \(P_1=0.4\) and all
other prices vanish. Goel's construction
\cite[Proposition~4.1]{goel} applied to these seven sites would use
fourteen protons. Here only the first site is paired. Both constructions
test four electrons since \(k=M-k=4\) for \(M=8\).
Table~\ref{tab:examples} and \eqref{eq:realized} give
\[
 \lim_{t\to\infty}t^4\D_4(Y(t))=\delta_v(4)>0.00579780 .
\]
The argument gives no explicit threshold for \(t\).

\smallskip\noindent
\emph{Three pairs, \(M=9\) and \(N=6\).}
Use the planar sites
\[
 (-1,0),\quad(1,0),\quad(0,1),\quad(-2.5,0.7),\quad(2.5,0.7),\quad(0,-2).
\]
Set \(v_1=v_2=v_3=-0.39\) and \(v_4=v_5=v_6=0\).

\smallskip\noindent
\emph{Six pairs, \(M=12\) and \(N=9\).}
We adapt the symmetric arrangement of \cite[Eq.~(22)]{dmln},
using the modified coordinates \((\pm1,0),(\pm12/5,0),(0,\pm1)\). Put \(v_i=-\frac12\sum_{j\ne i} w_{ij}\).
This gives the same cut identity as in \cite[Sec.~5.1]{goel}, here
for three vacancies at \(N=9\) on a different geometry. The cost in
\eqref{eq:fv} is minus half the weight of the cut separating a set
from its complement. Indeed each internal
edge cancels. The maximum cuts for sizes two and three have weights
\(240/119+2\sqrt2\) and \(7439/2184+\sqrt2\), respectively. Taking
complements gives \(f_v(4)=f_v(2)\), whence
\[
       \delta_v(3)=\frac{240}{119}+\sqrt2-\frac{7439}{2184}.
\]

\begin{table}[tb]
\centering\small
\caption{Finite minima in \eqref{eq:fv}. Each entry \(x\) in the
last four columns encloses the exact value in \([x,x+10^{-8})\).
The last column is computed before rounding the minima.}
\label{tab:examples}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}crrrrr@{}}
\toprule
Pairs&\(k\)&\(f_v(k-1)\)&\(f_v(k)\)&\(f_v(k+1)\)&\(\delta_v(k)\)\\
\midrule
1&4&\(0.60480769\)&\(2.12584343\)&\(3.64108137\)&\(0.00579780\)\\
3&3&\(-0.28000000\)&\(0.60428800\)&\(1.48116122\)&\(0.00741477\)\\
6&3&\(-2.42261693\)&\(-2.41017455\)&\(-2.42261693\)&\(0.02488475\)\\
\bottomrule
\end{tabular}
\end{table}

For the verification of Table~\ref{tab:examples}, observe that all
squared distances \(b\) are rational. Set \(a=\lfloor\sqrt{\lfloor10^{24}/b\rfloor}\rfloor\)
and enclose the inverse distance in \([a,a+1]10^{-12}\).
Add the rational costs to the bounds on internal edges in the
first two examples. For the last, sum over cut edges and multiply
by \(-1/2\), reversing the endpoints. At each cardinality minimize
the lower and upper endpoints separately. Across the three
cardinalities there are \(91,50,50\) subsets, respectively.
These comparisons establish strict signs without a numerical solution
of a Schr\"odinger equation.

\subsection{Further electron and proton numbers}
\begin{cor}\label{cor:ranges}
There exists a configuration of \(M\) protons with \(\D_N>0\)
under any one of the following conditions.
\begin{equation}\label{eq:ranges}
 \begin{array}{ll}
 N\ge3,& M\ge N+6,\\
 N\ge4,& M\ge N+4,\\
 N\ge6,& M\ge N+3.
 \end{array}
\end{equation}
\end{cor}
\begin{proof}
Use the three initial pairs \((N,M)=(3,9),(4,8),(6,9)\). The first
uses \eqref{eq:geometry} with \(v=0\), the other two the first two
rows of Table~\ref{tab:examples}. Write \(k_0=M-N\) at the starting
pair. In each example replace a zero-cost site by an arbitrary finite
number of distinct zero-cost sites in a ball of radius \(\varepsilon\)
about it, retaining the old point. All old competitors remain available
at sizes \(k_0-1,k_0,k_0+1\). Two vacancies in the ball would cost at
least \(1/(2\varepsilon)\) before the bounded local energies. Thus
for small \(\varepsilon\) at most one vacancy there occurs in a
minimizer. Moving it to the old point changes the cost by
\(O(\varepsilon)\). This preserves the strict sign and raises \(N\)
and \(M\) by the same arbitrary nonnegative integer.

Now adjoin \(b\) zero-cost sites mutually far apart and far from all
old sites. Denote by \(m'\) and \(f_v\) the site count and minimum
just before adjoining them. For \(k=k_0-1,k_0,k_0+1\) the new minimum
at \(k+b\) tends to
\[
             \min_{k\le h\le \min(k+b,m')} f_v(h)
\]
as the new distances tend to infinity. This follows by taking a
minimum over finitely many subsets. The displayed expression equals
\(f_v(k)\). Indeed, if \(h\ge1\) and \(h+1\) exceeds the number of
negative costs, deleting a zero-cost vacancy from a minimizing set
at \(h+1\) strictly lowers the cost. The only further comparison
needed is \(f_v(3)>f_v(2)\) in the three-pair example. This follows
from Table~\ref{tab:examples} and persists for small \(\varepsilon\).
Thus the sign persists at sufficiently large finite distances, with
\(M\) raised by \(b\) and \(N\) unchanged. Fix these sites before
applying Corollary~\ref{cor:realize}.
\end{proof}

The ranges \eqref{eq:ranges} are sufficient conditions. The least
number of protons that permits a violation remains undetermined by
these arguments. In particular the constructions leave open whether
a violation can occur at or immediately next to neutrality.

\appendix
\section{A short check of the nine-site comparison}\label{sec:hand}

Here is a way to check the sign in Theorem~\ref{thm:main} by hand.
It also identifies all three sets of maximizers without listing the
\(246\) competitors in Table~\ref{tab:main}. Call \(A_\pm,B_\pm,C,D\)
the inner sites and \(P_\pm,Q\) the outer sites. Use the integer
weights of Lemma~\ref{lem:arithmetic} with \(K=10^6\). The row sums
in the order \(A,B,C,D,P,Q\), identifying reflections, are
\[
 4\,009\,728,\quad3\,558\,720,\quad4\,017\,497,\quad
 3\,722\,631,\quad3\,224\,350,\quad2\,906\,478.
\]
Write \(AA\) for the two \(A\)'s and similarly for \(BB\). The
two \(AB\) columns below refer first to equal signs and then to
opposite signs. The inner edge weights are
\[
\begin{array}{@{}rrrrrrrrr@{}}
 AA&BB&AB&AB&AC&AD&BC&BD&CD\\
 \hline
 500000&217391&698430&298142&780868&581238&433148&328089&454545
\end{array}
\]
Adding the indicated row sums and subtracting internal edges gives
the following maxima by type. With one \(A\) and one \(B\) use
opposite signs. The table entries are lower bounds for \(K G(S)\)
at the best choice of signs, with errors less than \(c_n\).

\begin{center}
\small
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}lr@{\qquad\qquad}lr@{\qquad\qquad}lr@{}}
\toprule
\multicolumn{2}{c}{Pairs}&\multicolumn{2}{c}{Triples}&
\multicolumn{2}{c}{Quadruples}\\
\cmidrule(lr){1-2}\cmidrule(lr){3-4}\cmidrule(lr){5-6}
\(AA\)&7519456&\(AAB\)&10081604&\(AABB\)&12426361\\
\(AB\)&7270306&\(AAC\)&9975217&\(AABC\)&12104217\\
\(AC\)&7246357&\(AAD\)&10079611&\(AABD\)&12313670\\
\(AD\)&7151121&\(ABB\)&9913205&\(AACD\)&12080827\\
\(BB\)&6900049&\(ABC\)&10073787&\(ABBC\)&12283538\\
\(BC\)&7143069&\(ABD\)&10083610&\(ABBD\)&12398420\\
\(BD\)&6953262&\(ACD\)&9933205&\(ABCD\)&12432546\\
\(CD\)&7285583&\(BBC\)&10051250&\(BBCD\)&12663158\\
&&\(BBD\)&9966502\\
&&\(BCD\)&10083066\\
\bottomrule
\end{tabular}
\end{center}

Each outer site has \(p_i<3.225\), and the diameter
is less than \(4.7\). A pair meeting the outer sites scores below
\(3.225+4.02\). A triple with at least two outer sites scores below
\(2(3.225)+4.02-3/5=9.87\). With just one outer site, the bound for the
triple depends on the inner pair.
\[
 \begin{array}{ll}
 AA& 7.520+3.225-0.74=10.005,\\
 \text{a pair containing }B& 7.271+3.225-2/4.7<10.071,\\
 AC,AD,CD&7.286+3.225-2/4=10.011.
 \end{array}
\]
Indeed the two edges from \(AA\) to an outer site sum to either
\(2/\sqrt{7.25}\) or \(1/\sqrt{3.94}+1/\sqrt{13.14}\). All distances
from \(A,C,D\) to an outer site are less than four.

Removing one outer site from a quadruple with at least two leaves a
triple of score below \(10.071\), giving an upper bound
\(10.071+3.225-3/4.7<12.658\). With just one outer site, at least two
of its three distances to the inner sites are below four by direct
inspection of \eqref{eq:geometry}. Thus the score is below
\(10.084+3.225-2/4-1/4.7<12.597\). The inner maximizers therefore
suffice. In particular
\[
 10^6\delta>7\,519\,456+12\,663\,158-2(10\,083\,610+21)
             =15\,352 .
\]
This weaker bound still gives \(L\D_3>0.01\) in \eqref{eq:threshold}.

\clearpage
\section*{Data and code availability}
\phantomsection\addcontentsline{toc}{section}{Data and code availability}
All coordinates and integer comparison rules are given in the text.
The \texttt{anc/} directory in the source archive contains the coordinates
at \(L=100\) in \texttt{geometry\_bohr.csv}. Run \texttt{verify\_nine.py},
\texttt{verify\_hand.py} and \texttt{verify\_extensions.py} in that
directory using Python~3.9 or later. Each script uses only the standard
library. The corresponding \texttt{.log} files give the expected output.
The scripts check finite comparisons and scalar inequalities.
The analytic estimates are proved in the text.

\section*{Use of generative AI}
\phantomsection\addcontentsline{toc}{section}{Use of generative AI}
We used ChatGPT (OpenAI) to help search for proton configurations,
develop the proofs, write the verification scripts, and draft and revise
the manuscript. We take full responsibility for the paper and its
supplementary material.

\begingroup
\small
\phantomsection
\endgroup
\end{document}